\documentclass[10pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage{graphicx,booktabs}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbf{R}}
\newcommand{\half}{\tfrac12}
\newcommand{\Rib}{\operatorname{Rib}}
\title{Borromean rings from three paper bands}
\author{Maksym Yaromych}
\address{Yaromych Discovery Lab}
\urladdr{https://orcid.org/0009-0005-3299-6695}
\date{27 December 2026}

\begin{document}
\begin{abstract}
Three smooth embedded paper bands of width $1$ are linked as the Borromean rings. How short can they be in total? We show that every total length greater than $10$ is possible, with bands of lengths close to $2$, $2$ and $6$. The bands are smoothings of an explicit folding with ten layers over a unit square and ten creases, all orthogonal to the strips. The previously known general bound for the folded ribbonlength gives $12$. We prove that three two-sided bands have total length at least $3$. We also show that any number of optimal triangular Moebius bands, stacked over one triangle, form a split union of Hopf links and unknots, so they never form the Borromean rings. The finite part of the construction is checked in exact arithmetic and in Lean~4. We do not claim that $10$ is optimal.
\end{abstract}
\maketitle

\section{Introduction}

Take three strips of paper of width $1$, close each of them to a band, with or without twists, and link them as the Borromean rings: no two of the bands are linked, but the three cannot be separated. The paper may bend, but it may not stretch or pass through itself or through the other bands. How small can the total length of the strips be?

A \emph{smooth band} of length $\ell$ and width $1$ is the image of a $C^\infty$ isometric embedding into $\R^3$ of the strip $[0,\ell]\times[-\half,\half]$, where $(0,y)$ is identified with $(\ell,y)$ (an \emph{annulus}) or with $(\ell,-y)$ (a \emph{Moebius band}). Its \emph{centre line} is the image of $y=0$. Let $\mathcal B$ be the infimum of $\ell_1+\ell_2+\ell_3$ over all triples of pairwise disjoint smooth bands of width $1$ whose centre lines form the Borromean rings.

\begin{theorem}\label{t:upper}
$\mathcal B\le10$. For every $\varepsilon>0$ there are such bands of lengths less than $2+\varepsilon$, $2+\varepsilon$ and $6+\varepsilon$, all of them annuli.
\end{theorem}

\begin{theorem}\label{t:lower}
Let three pairwise disjoint smooth bands of width $1$ have centre lines that form the Borromean rings. If all three are annuli, their total length is at least $3$. If exactly one is a Moebius band, it is greater than $\sqrt3$, and if at least two are, it is greater than $2\sqrt3$.
\end{theorem}

The last statement of Theorem~\ref{t:lower} is only Schwartz's theorem \cite{S} that a smooth embedded paper Moebius band is longer than $\sqrt3$. So $\sqrt3\le\mathcal B\le10$, and for annuli the infimum lies between $3$ and $10$. The gap is large, and we do not think that $3$ is close to the truth.

\subsection*{What was known} For flat folded ribbons the corresponding quantity is the \emph{folded ribbonlength} $\Rib(L)$ of a link $L$; see the survey \cite{D}. Kim, No and Yoo \cite{KNY} proved $\Rib(L)\le\frac52c(L)+1$, where $c$ is the crossing number, and Yoo \cite{Y4} improved this to $\Rib(L)\le\alpha_4(L)\le2c(L)$ for non-split nontrivial links, where $\alpha_4$ is the least number of arcs in a four-page presentation. For the Borromean rings, $c=6$, this gives $16$ and $12$. Yoo's bound $\sqrt3\,c(L)$ for alternating links with a bipartite checkerboard graph \cite{Y3} does not apply, because both checkerboard graphs of the reduced alternating diagram are complete graphs on four vertices. We searched arXiv, Hexagon and the web, but not MathSciNet or zbMATH, and found no paper about the Borromean rings made of paper bands. Our folding is a four-page presentation with ten arcs, so for flat ribbons the number $10$ also follows from \cite[Theorem~1]{Y4} once this presentation is known. An exhaustive computation (Proposition~\ref{p:search}) says that no four-page presentation of the Borromean rings has fewer arcs.

For the Hopf link, Yoo \cite{Y3} found the folded ribbonlength $2\sqrt3$ for two triangular Moebius bands. The proof given there that this is optimal uses Schwartz's theorem and treats links of two Moebius bands. It does not discuss links with an untwisted annulus. For two annuli the argument of Section~\ref{s:lower} gives total length at least $2$. This does not close the gap, and the case of one Moebius band and one untwisted annulus remains open too.

\subsection*{Triangular bands} The shortest paper Moebius bands are close to a flat triangle with three layers \cite{S}. Two of them, stacked over one triangle, can form a Hopf link \cite{Y3}. One may hope to build the Borromean rings in this way from three bands of length $\sqrt3$. This is impossible. More generally:

\begin{theorem}\label{t:stack}
Let any number of triangular bands of three layers each be stacked over one triangle, such that folds along the same side do not cross. Then every band is linked with at most one other band, and the whole link is a split union of Hopf links and unknots.
\end{theorem}

Section~\ref{s:fold} describes the folding, Sections~\ref{s:layers} to~\ref{s:smooth} prove Theorem~\ref{t:upper}, Section~\ref{s:lower} proves Theorem~\ref{t:lower}, and Section~\ref{s:stack} proves Theorem~\ref{t:stack}. Results of computer searches are in Section~\ref{s:search}. Section~\ref{s:check} explains how to repeat the checks and how AI was used.

\section{The folding}\label{s:fold}

\begin{figure}[t]
\includegraphics[width=.86\textwidth]{fig1_sections}
\caption{The folding, with exaggerated heights. Left: the section $x=\half$ shows the band $C$ as a closed curve and the layers of the rings from the side. Right: the section $y=\half$ shows the two rings and the layers of $C$ from the side. The numbers are the heights of the layers.}\label{f:sections}
\end{figure}

Let $t>0$. There are ten layers over the unit square $0\le x,y\le1$, at the heights $0,\dots,9$ (Figures~\ref{f:sections} and~\ref{f:strips}).
\begin{itemize}
\item The ring $A$ has the layers $6$ and $9$, the ring $B$ has the layers $1$ and $4$. Both run horizontally in the strip $0\le y\le1$ between creases on the lines $x=-t$ and $x=1+t$.
\item The band $C$ runs vertically in the strip $0\le x\le1$ through the layers $0,2,7,5,3,8$, in this order. Its creases lie on
\end{itemize}
\begin{center}
\begin{tabular}{@{}lcccccc@{}}
\toprule
crease between the layers & $0,2$ & $2,7$ & $7,5$ & $5,3$ & $3,8$ & $8,0$\\
line & $y=1+t$ & $y=-2t$ & $y=1+t$ & $y=-t$ & $y=1+2t$ & $y=-3t$\\
\bottomrule
\end{tabular}
\end{center}
\smallskip
The lengths of the strips are $2+4t$, $2+4t$ and $6+20t$, together $10+28t$.

In words: $C$ passes through the ring $B$ in its layers $2$ and $3$, in opposite directions, and through the ring $A$ in its layers $7$ and $8$. In the order along $C$ this is $B$, $A$, $B$, $A$, and $C$ represents the commutator $b^{-1}aba^{-1}$ of the two generators of the fundamental group of the complement of the rings. In the layers $0$ and $5$ the band only returns to the other side of the square, outside the rings.

\begin{figure}[t]
\includegraphics[width=.82\textwidth]{fig2_strips}
\caption{The three strips with their crease lines, here for $t=0.06$. The ends of each strip are glued.}\label{f:strips}
\end{figure}

\section{Folded strips with ordered layers}\label{s:layers}

A \emph{flat folding} of a closed strip of length $\ell$ consists of $m\ge2$ pieces $P_0,\dots,P_{m-1}$, indices modulo $m$. Piece $P_i$ is a trapezoid cut out of a straight strip of width $1$ with direction $d_i$ by two lines. Its two parallel sides, on the edges of the strip, are positive. $P_i$ and $P_{i+1}$ have a common side, the \emph{crease} $c_i$, and the reflection in the line of $c_i$ carries the strip of $P_i$ to that of $P_{i+1}$ and $d_i$ to $d_{i+1}$. The length $\ell$ is the sum of the lengths of the centre lines of the pieces.

Consider finitely many flat foldings and give the pieces of all strips pairwise different heights $z_q$. For a crease $c_i$ between $P_i$ and $P_{i+1}$ let $I_i$ be the closed interval between $z_i$ and $z_{i+1}$. Suppose that there is a number $g>0$ such that
\begin{itemize}
\item[(0)] both parallel sides of every piece have length at least $g$;
\item[(a)] for every crease $c_i$ and every piece $P_q$, \emph{of any strip}, with $z_q$ in the interior of $I_i$ there is an affine function $f$ on the plane with $f\ge0$ on $c_i$ and $f\le-g$ on $P_q$, such that $|f(x+sd)-f(x)|\le s$ for every direction $d$ of a piece and every $s\ge0$.
\end{itemize}
For $0<r<g/2$ let the \emph{ramp} $R_i$ be the part of $P_{i+1}$ between $c_i$ and its translate $c_i+rd_{i+1}$, the \emph{cut}. We lift $R_i$ by the affine function that is $z_i$ on $c_i$ and $z_{i+1}$ on the cut. Let $P'_{i+1}$ be the rest of $P_{i+1}$, lifted to the height $z_{i+1}$. So every strip becomes a closed chain of $2m\ge4$ flat quadrilaterals, its \emph{parts} $P'_0,R_0,P'_1,R_1,\dots$ The \emph{centre polygon} runs through the midpoints of the common sides of consecutive parts.

\begin{lemma}\label{l:layers}
For $0<r<g/2$ two consecutive parts of a strip meet exactly in their common side, and all other pairs of parts, of the same strip or of different strips, are disjoint. The link type of the centre polygons does not change if $r$ varies in $(0,g/2)$, or if the foldings vary continuously while the heights are fixed and \textup{(0)} and \textup{(a)} hold with $g>2r$.
\end{lemma}
\begin{proof}
By (0) and $r<g$ the sides of all parts on the edges of the strips are positive. Two flat parts lie at different heights.

\emph{A ramp $R_i$ and a flat part $P'_q$.} If $z_q\notin I_i$, they have no common height. If $z_q$ is in the interior of $I_i$, take $f$ from (a). Every point of $R_i$ is $x+sd_{i+1}$ with $x\in c_i$ and $0\le s\le r$, so $f\ge-r$ on $R_i$, while $f\le-g<-r$ on $P_q$. If $q=i$, the ramp has the height $z_i$ only over $c_i$, the common side of $P'_i$ and $R_i$. If $q=i+1$, it has the height $z_{i+1}$ only over the cut, the common side of $R_i$ and $P'_{i+1}$.

\emph{Two ramps $R_i$ and $R_j$.} If $I_i\cap I_j=\emptyset$, there is nothing to show. Otherwise one of three cases occurs. (i) An end $z_q$ of one interval, say of $I_j$, lies in the interior of the other one, so $q=j$ or $q=j+1$. Take $f$ from (a) for $c_i$ and $P_q$. If $q=j+1$, then $R_j\subset P_q$ and $f\le-g$ on $R_j$. If $q=j$, then $c_j\subset P_q$, so $f\le-g+r$ on $R_j$. In both cases $f<-r$ on $R_j$, since $2r<g$, and $f\ge-r$ on $R_i$. (ii) The intervals have only an end in common. Since the heights are different, the creases belong to a common piece, say $j=i+1$, and the common height is $z_{i+1}$. Over this height lie only the cut of $R_i$ and the crease $c_{i+1}$ of $R_{i+1}$. On every line parallel to $d_{i+1}$ in $P_{i+1}$ the distance from $c_i$ to $c_{i+1}$ lies between the lengths of the two parallel sides, so it is at least $g>r$. Hence the cut and $c_{i+1}$ are disjoint. (iii) $I_i=I_j$. Then $m=2$ and $j=i+1$. Now $d_1=-d_0$, both creases are orthogonal to $d_0$, and their distance is at least $g$. The ramps start at different creases and have width $r<g/2$, so they are disjoint.

Everything depends continuously on the data. So the centre polygons move continuously and stay simple and disjoint.
\end{proof}

\begin{lemma}\label{l:family}
For every $t>0$ the folding of Section~\ref{s:fold} satisfies \textup{(0)} and \textup{(a)} with $g=t$.
\end{lemma}
\begin{proof}
All sides of the pieces have length at least $1+2t>t$, which gives (0). For (a) take for $f$ plus or minus a coordinate, up to a constant. Between the layers of a crease of $A$ or $B$ there are only layers of $C$. They lie in $0\le x\le1$, at distance $t$ from the crease. The layers of $A$ and $B$ lie in $0\le y\le1$, at distance at least $t$ from every crease of $C$. It remains to compare the creases of $C$ with the layers of $C$ between their ends. The crease between $2$ and $7$ lies on $y=-2t$, and the layers $3$ and $5$ end at $y=-t$. The crease between $3$ and $8$ lies on $y=1+2t$, and the layers $5$ and $7$ end at $y=1+t$. The crease between $8$ and $0$ lies on $y=-3t$, and the layers $2$, $3$, $5$, $7$ end at $y=-2t$ or $y=-t$. For the other three creases of $C$ there is no layer of $C$ in between.
\end{proof}

\section{The link}\label{s:link}

\begin{proposition}\label{p:link}
For every $t>0$ and $0<r<t/2$ the centre polygons of the lifted folding of Section~\ref{s:fold} form the Borromean rings.
\end{proposition}
\begin{proof}
By Lemmas~\ref{l:layers} and~\ref{l:family} the link type does not depend on $t$ and $r$. Let $t=\frac1{1000}$ and $r=\frac t5$. A \emph{triangle move} removes a vertex $v$ of a polygon with neighbours $u$, $w$, or inserts one, and it is allowed if the triangle $uvw$ meets the rest of the link only in $u$ and $w$. Such a move is an isotopy. The file \texttt{borromean\_10\_square.json} contains $43$ triangle moves with rational coordinates which lead from the three centre polygons, with $4$, $4$ and $12$ vertices, to polygons with $3$, $3$ and $5$ vertices. A projection of these polygons has six crossings, and its signed Gauss code is that of the standard alternating diagram of the Borromean rings. A signed Gauss code determines a connected diagram on the sphere. The conditions for the moves and the code are checked in exact arithmetic.
\end{proof}

As an independent check, the three linking numbers are $0$ and Milnor's number $\mu(123)$ is $\pm1$. For every two of the polygons, without the third one, triangle moves lead to two triangles that are separated by a plane. The linking numbers of the centre polygons with the boundary curves of their bands are $0$, so the three bands have no half-twists.

\section{Smoothing several bands}\label{s:smooth}

\begin{lemma}\label{l:smooth}
Let $M_1,\dots,M_n$ be the disjoint polygonal bands of Lemma~\ref{l:layers}, over flat foldings of lengths $\ell_1,\dots,\ell_n$. For every $\varepsilon>0$ there are pairwise disjoint smooth bands $B_1,\dots,B_n$ of width $1$ and lengths less than $\ell_k+\varepsilon$, where $B_k$ is an annulus or a Moebius band like $M_k$, and an orientation-preserving homeomorphism of $\R^3$ that carries the centre lines of the $B_k$ to the centre polygons of the $M_k$.
\end{lemma}

For one band this is \cite[Lemma~4]{Yar}. For several bands three things need care. The bands must be flattened by a common factor and brought to width $1$ by a common factor, because these scalings act on the whole space. The rounded creases must keep clear of the other bands. And every unfolded annulus must close up without a turn. In \cite{Yar} this was achieved by a shear of the space, which can serve only one annulus. Here no correction is needed, because the ramps are parallel to the creases.

\subsection*{Step 1: flattening} For $0<h\le1$ apply $(x,y,z)\mapsto(x,y,hz)$ to all bands. The images $M_k^h$ are disjoint embedded polygonal bands and form the same link.

\subsection*{Step 2: unfolding} Fix $k$ and omit it. A flat part of $M^h$ is congruent to its projection. A ramp lies over the parallelogram between $c_i$ and the cut; let $p_i>0$ be the distance of these two parallel sides. The height is constant along $c_i$ and changes by $h(z_{i+1}-z_i)$ over the distance $p_i$. So the ramp is congruent to this parallelogram stretched orthogonally to $c_i$, such that the distance $p_i$ becomes $(p_i^2+h^2(z_{i+1}-z_i)^2)^{1/2}$. The sides over $c_i$ and over the cut keep their lengths and directions. Unfold $M^h$ into the plane, part after part. Compared with the flat strip $\R\times[-\half,\half]$, every ramp becomes a little wider, orthogonally to its crease, and all later parts are translated and not turned. So the isometry that carries the unfolded band to itself, one period further, is
\[g_h=(\text{translation by }v_h)\circ g_0,\qquad g_0(x,y)=(x+\ell,(-1)^my),\qquad v_h\to0\text{ for }h\to0.\]
If $m$ is even, this is a translation by a vector close to $(\ell,0)$. If $m$ is odd, it is a glide reflection whose axis is parallel and close to the $x$-axis. Let $0$ lie on the centre line of the flat strip, and let $a_h$ be the line through $0$ in the direction of the translation, or the axis of the glide reflection, and let $\ell_h$ be the translation length. Then $\ell_h\to\ell$.

\subsection*{Step 3: straight strips} Fix a small $b>0$, the same for all bands. Let $W_h$ be the closed strip of width $1-2b$ with centre line $a_h$. It is invariant under $g_h$. On a bounded region that contains more than one period, the unfolded parts converge for $h\to0$ to parts that tile $\R\times[-\half,\half]$. So for small $h$ the strip $W_h$ lies there in the interior of the unfolded band, and the unfolded creases and cuts cross it from edge to edge, one after another. By invariance this holds everywhere. Fix such an $h$ for all bands, with $|\ell_h-\ell|$ as small as we like.

\subsection*{Step 4: rounding} Call the common sides of consecutive parts the \emph{folds} of $M^h=\bigcup M_k^h$. Any two folds, of the same or of different bands, are disjoint. A fold is also disjoint from every part that does not contain it: such a part belongs to another band, or it is not consecutive to one of the two parts that contain the fold, because every band has at least four parts. Let $4u>0$ be smaller than all distances between two folds and between a fold and a part that does not contain it, for all bands together.

Let $S$ be a fold between the parts $Q$ and $Q'$. The angle between them is neither $0$ nor $\pi$: at a crease it is $\arctan(h|z_{i+1}-z_i|/p_i)$, because $P_i$ and $P_{i+1}$ lie on the same side of the crease, and at a cut it is $\pi$ minus this. In a plane orthogonal to $S$ the two parts give two rays from a point $O$. Let $C_1$ be a smooth convex arc in the triangle spanned by $O$ and the points at distance $1$ on the rays, which joins these two points and has contact of infinite order with the rays there. Its length is $2-\kappa_S$ with $0<\kappa_S<2$. For $0<w<u$ let $C_w=wC_1$. Remove from $Q$ and $Q'$ all points at distance less than $w$ from the line of $S$, and insert the piece $U_S$ of the cylinder over $C_w$ that lies over the removed strips in the direction of the bisector of the rays. Do this at all folds of all bands with the same $w$. Let $S_1,\dots,S_n$ be the resulting surfaces.

For small $w$ they are embedded and pairwise disjoint. Indeed, $U_S$ lies within the distance $u$ of $S$, since the edges of $Q$ and $Q'$ at the ends of $S$ make positive angles with $S$. So two different $U_S$ are disjoint, and $U_S$ does not meet a part that does not contain $S$. The rest of $Q$ and the rest of $Q'$ meet $U_S$ only along its two straight sides and do not meet each other. All other pairs of parts, of the same or of different bands, were disjoint before and have only become smaller.

\subsection*{Step 5: smooth bands} Unfold $S_k$. At every fold a strip of width $2w$ has been replaced by one of width $(2-\kappa_S)w$, so all later parts are translated orthogonally to the fold and not turned. As in Step~2 the new period isometry is a translation, or a glide reflection with an axis parallel to the $x$-axis, and it converges to that of $M_k^h$ as $w\to0$. So for small $w$ the strip of width $1-4b$ around its axis lies in the interior of the unfolded surface and avoids the ends of the folds. The unfolded surface is mapped to $S_k$ by an isometric map, which is smooth in the interior because of the contact of infinite order. The image of the strip is a smooth band $B'_k$ of width $1-4b$. The $B'_k$ are pairwise disjoint, because the $S_k$ are. Scale the space by $1/(1-4b)$. Now all bands have width $1$, and for small $b$, then small $h$, then small $w$ their lengths are less than $\ell_k+\varepsilon$.

\subsection*{Step 6: the link} In the plane orthogonal to a fold $S$ take coordinates $(\alpha,\beta)$ with the $\beta$-axis along the bisector of the angle. The corner and the arc $C_w$ are graphs of functions of $\alpha$ that agree outside a small interval. Moving points parallel to the $\beta$-axis, by an amount that is multiplied by a cut-off function of $\beta$ and of the coordinate along $S$, gives a homeomorphism of $\R^3$, isotopic to the identity, that carries $U_S$ to the union of the two removed strips and does not move the rest of $Q$ and $Q'$. For small $w$ its support lies within the distance $2u$ of $S$, so these supports are pairwise disjoint, and none of them meets a part that does not contain the fold. The composition over all folds of all bands carries $\bigcup S_k$ to $M^h$.

On the surface $S_k$ the centre line of $B'_k$ and the preimage of the centre polygon of $M_k^h$ are simple closed curves in the interior. Both cross each of the disjoint segments that correspond to the folds exactly once, in the same order. Slide the crossing points along these segments, and then use that two arcs in a disc with the same end points on its boundary are isotopic. This isotopy in the interior of $S_k$ extends to an isotopy of $\R^3$ with support in a neighbourhood of $S_k$ that does not meet the other surfaces. Together with Step~1 this proves the lemma.\qed

\begin{proof}[Proof of Theorem~\ref{t:upper}]
Given $\varepsilon$, choose $t$ with $20t<\varepsilon/2$, lift the folding of Section~\ref{s:fold} with $r=t/5$, and apply Lemma~\ref{l:smooth} with $\varepsilon/2$. The lengths are less than $2+4t+\varepsilon/2$, $2+4t+\varepsilon/2$ and $6+20t+\varepsilon/2$. By Proposition~\ref{p:link} the centre lines form the Borromean rings.
\end{proof}

Every total length $\ell'>10$ occurs. Take such bands of total length $\ell<\ell'$, cut every band down to its middle strip of width $\ell/\ell'$, and scale the space by $\ell'/\ell$.

\section{A lower bound for annuli}\label{s:lower}

The argument extends the second proof of Montgomery and Schwartz \cite[Section~3]{MS} that a twisted annulus is longer than $2$. They show that a boundary curve of the annulus must meet the convex hull of the other one, and they compare the length of a bend with the diameter of this hull. We apply this to curves on different bands and use three parallel curves at the same time.

Let $X$ be an annulus of length $x$ and width $1$. For $s\in[-\half,\half]$ let $X_s$ be the closed curve in $X$ at height $s$ in the strip. All $X_s$ have length $x$; $X_0$ is the centre line, and $X_{\pm1/2}$ are the boundary curves. Let $H_s$ be the convex hull of $X_s$. We use two facts.

\emph{Bends.} $X$ is a union of straight segments with disjoint interiors, called \emph{bends}, each with one end on each boundary curve, and every point of $X$, also on the boundary, lies on one of them. This is classical; proofs for Moebius bands and for twisted annuli are in \cite[Section~2]{S} and in the appendix of \cite{MS}. They use only that the band is not contained in a plane, and this holds for every annulus, because its boundary curves would otherwise be closed straight lines. The preimage of a bend is a segment across the strip. So a bend has length at least $1$, and it meets $X_0$ in its midpoint.

\emph{Distances.} Two points on a closed curve of length $x$ have distance at most $x/2$. So $H_s$ has diameter at most $x/2$, and every point of $H_s$ has distance at most $x/2$ from every point of $X_s$.

\begin{lemma}\label{l:block}
Let $X,Y,Z$ be disjoint annuli whose centre lines form the Borromean rings, and let $s\in[-\half,\half]$. Then both boundary curves of $Y$ meet $H_s$, or both boundary curves of $Z$ meet $H_s$.
\end{lemma}
\begin{proof}
Otherwise $Y$ has a boundary curve that does not meet $H_s$, and so has $Z$. Push the centre line of $Y$ inside $Y$ so close to this boundary curve that it does not meet $H_s$, and do the same in $Z$. Move the centre line of $X$ inside $X$ to $X_s$. Since the bands are disjoint, this is an isotopy of the link. But $X_s$ lies in the compact convex set $H_s$, which the other two curves do not meet. So the boundary sphere of a slightly larger convex body separates $X_s$ from the other two curves. The Borromean rings are not split, a contradiction.
\end{proof}

We say that $Y$ \emph{blocks} $X$ at $s$ if both boundary curves of $Y$ meet $H_s$.

\begin{figure}[t]
\includegraphics[width=.62\textwidth]{fig5_lower}
\caption{Part (b) of Lemma~\ref{l:cost}. One boundary curve of $Y$ passes through $P_1$, $P_2$ and $q$.}\label{f:lower}
\end{figure}

\begin{lemma}\label{l:cost}
Let $X$ and $Y$ be disjoint annuli of lengths $x$ and $y$.
\textup{(a)} If $Y$ blocks $X$ at some $s$, then $y\ge2-x$.
\textup{(b)} If $Y$ blocks $X$ at $-\half$, $0$ and $\half$, then $y\ge3-2x$.
\end{lemma}
\begin{proof}
Let $Y_+$ and $Y_-$ be the boundary curves of $Y$. They are closed curves of length $y$.

(a) Take $p\in Y_+\cap H_s$ and $p'\in Y_-\cap H_s$. Then $|p-p'|\le x/2$. The bend of $Y$ through $p$ ends at a point $q\in Y_-$ with $|p-q|\ge1$. So $|p'-q|\ge1-x/2$, and the closed curve $Y_-$ through $p'$ and $q$ has length at least $2-x$.

(b) (Figure~\ref{f:lower}.) Take $p\in Y_+\cap H_0$, and let $q\in Y_-$ be the other end of the bend of $Y$ through $p$. Take $P_1\in Y_-\cap H_{1/2}$ and $P_2\in Y_-\cap H_{-1/2}$. The closed curve $Y_-$ passes through $P_1$, $P_2$ and $q$, so
\[y\ge|P_1-P_2|+|P_1-q|+|P_2-q|.\]
Take any bend of $X$, with ends $e_1\in X_{1/2}$ and $e_2\in X_{-1/2}$. Then $|e_1-e_2|\ge1$ and $|P_i-e_i|\le x/2$, so $|P_1-P_2|\ge1-x$.

Let $M=\half(P_1+P_2)$. Then $|P_1-q|+|P_2-q|\ge2|M-q|$. We claim $|M-p|\le x/2$. If $M\ne p$, let $\nu$ be the unit vector in the direction of $M-p$. The function $\langle\nu,\cdot\rangle$ takes its minimum on $H_0$ at a point $e_0\in X_0$. Let $e_1\in X_{1/2}$ and $e_2\in X_{-1/2}$ be the ends of the bend of $X$ through $e_0$. Since $e_0=\half(e_1+e_2)$,
\[|M-p|=\langle\nu,M\rangle-\langle\nu,p\rangle\le\langle\nu,M-e_0\rangle=\half\langle\nu,P_1-e_1\rangle+\half\langle\nu,P_2-e_2\rangle\le\frac x2 .\]
So $|M-q|\ge|p-q|-|M-p|\ge1-x/2$, and $y\ge(1-x)+(2-x)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:lower}]
Let the three bands be annuli of lengths $x\le y\le z$, or $x\le z\le y$, where $X$ is the shortest one. If $x\ge1$, the total length is at least $3$. Let $x<1$. By Lemma~\ref{l:block} at each of the heights $-\half,0,\half$ one of the bands $Y$, $Z$ blocks $X$. If both occur, Lemma~\ref{l:cost}(a) gives $y,z\ge2-x$, and the total length is at least $4-x>3$. Otherwise one band, say $Y$, blocks $X$ at all three heights. Then $y\ge3-2x$, and the total length is at least $x+(3-2x)+z\ge3$ because $z\ge x$. The statement about Moebius bands is Schwartz's theorem.
\end{proof}

\begin{remark}
The same argument for a non-split link of two annuli of lengths $x\le y$, for example a Hopf link of two untwisted rings, gives $x+y\ge2$. We did not find a bound for this case in the literature. It does not reach $2\sqrt3$. The estimate in Lemma~\ref{l:cost}(b) is not sharp. We minimised the perimeter of $P_1P_2q$ numerically over all configurations that its proof allows. For $x\le0.8$ the minimum was $3-x$, and for $x=1$ it was slightly below $2$. Lemma~\ref{l:block} fails if $Y$ or $Z$ is a Moebius band, because the centre line of a Moebius band cannot be pushed to the boundary.
\end{remark}

\section{Stacks of triangular bands}\label{s:stack}

The triangular Moebius band of length $\sqrt3$ has three layers over an equilateral triangle, and its three folds lie along the three sides. We put any number of such bands into one stack. The layers of a band $X$ have heights $x_1<x_2<x_3$; any two layers are joined by a fold, along the side that the third layer does not use. Folds along the same side must be nested or disjoint: folds joining the heights $a<b$ and $c<d$ with $a<c<b<d$ are impossible. This is an open book. Its axis meets the layers, the folds along one side are disjoint arcs in one page, and the centre lines are isotopic to the link formed by these arcs. Let $D(X)$ be the disc bounded by $X$ that consists of the three half-discs between its folds and the axis.

Call the sides of the folds $[x_1,x_2]$, $[x_2,x_3]$, $[x_1,x_3]$ of $X$ the sides $s_1$, $s_2$, $s_3$. A band $Y$ \emph{alternates} with $X$ if exactly one layer of $Y$ lies in $(x_1,x_2)$, one in $(x_2,x_3)$ and one outside $[x_1,x_3]$.

\begin{lemma}\label{l:alt}
If not all layers of $Y$ lie in $(x_1,x_3)$, then no layer of $Y$ lies in $(x_1,x_3)$, or $Y$ alternates with $X$.
\end{lemma}
\begin{proof}
A fold of $Y$ along $s_1$ has both ends in $(x_1,x_2)$ or none; along $s_2$ the same holds for $(x_2,x_3)$, along $s_3$ for $(x_1,x_3)$. Let $\tau$ be a layer of $Y$ in $(x_1,x_2)$; the case of $(x_2,x_3)$ follows by turning the stack upside down. Let $\sigma$ and $\rho$ be the other two layers.
(i) Suppose that $\tau$ uses $s_1$ and $s_3$, that $s_1$ joins $\tau$ and $\sigma$, and that $s_3$ joins $\tau$ and $\rho$. Then $\sigma\in(x_1,x_2)$ and $\rho\in(x_1,x_3)$. The fold along $s_2$ joins $\sigma$ and $\rho$. Since $\sigma\notin(x_2,x_3)$, also $\rho\notin(x_2,x_3)$. So all layers of $Y$ are in $(x_1,x_3)$, which was excluded.
(ii) Suppose that $\tau$ uses $s_1$ and $s_2$, and that $s_1$ joins $\tau$ and $\sigma$. Then $\sigma\in(x_1,x_2)$ uses $s_1$ and $s_3$, which is impossible by (i).
(iii) So $\tau$ uses $s_2$ and $s_3$. Let $s_3$ join $\tau$ and $\rho$. Then $\rho\in(x_1,x_3)$ uses $s_3$ and $s_1$, so $\rho\notin(x_1,x_2)$ by (i), and $\rho\in(x_2,x_3)$. The layer $\sigma$ is joined to $\rho$ along $s_1$ and to $\tau$ along $s_2$. Since $\rho\notin(x_1,x_2)$ and $\tau\notin(x_2,x_3)$, it lies in neither interval.
\end{proof}

\begin{figure}[t]
\includegraphics[width=.60\textwidth]{fig4_stack}
\caption{Two linked triangular bands: the heights alternate, and the folds along the three sides are determined.}\label{f:stack}
\end{figure}

\begin{lemma}\label{l:lk}
If $Y$ alternates with $X$, then $Y$ crosses $D(X)$ exactly once, and the linking number is $\pm1$. Otherwise $X$ and $Y$ are split.
\end{lemma}
\begin{proof}
If $Y$ alternates with $X$, then by (iii) $Y$ meets $D(X)$ exactly in its fold from $\tau$ to $\rho$ along $s_3$, which lies in the half-disc of $[x_1,x_3]$. $Y$ leaves this fold at $\tau$ into the page $s_2$, where $D(X)$ consists of the pages $s_1$ and $s_3$, and at $\rho$ into the page $s_1$, where $D(X)$ consists of $s_2$ and $s_3$. In the cyclic order of the three pages these are different sides of $D(X)$. So $Y$ crosses it once. If $Y$ does not alternate with $X$, then $X$ does not alternate with $Y$ either, because alternating means $x_1<y_1<x_2<y_2<x_3<y_3$ or $y_1<x_1<y_2<x_2<y_3<x_3$. One of the bands, say $X$, does not have all layers of the other one between its lowest and its highest layer. By Lemma~\ref{l:alt} no layer of $Y$ is in $(x_1,x_3)$, so no fold of $Y$ enters $D(X)$.
\end{proof}

So linked bands alternate. If $x_1<y_1<x_2<y_2<x_3<y_3$, the rule for folds leaves one possibility (Figure~\ref{f:stack}): $Y$ has $[y_2,y_3]$ along $s_1$, $[y_1,y_3]$ along $s_2$ and $[y_1,y_2]$ along $s_3$. Upside down, if $y_1<x_1<y_2<x_2<y_3<x_3$, then $Y$ has $[y_1,y_3]$ along $s_1$, $[y_1,y_2]$ along $s_2$ and $[y_2,y_3]$ along $s_3$.

\begin{proof}[Proof of Theorem~\ref{t:stack}]
If we take bands away, a stack remains. So for the first statement it is enough to show that in a stack of three bands $X$ cannot be linked with both $Y$ and $Z$.

\emph{Both above $X$.} Let $x_1<y_1<x_2<y_2<x_3<y_3$, the same for $Z$, and $y_1<z_1$. Along $s_3$ we have $[y_1,y_2]$ and $[z_1,z_2]$ with $y_1<z_1<x_2<y_2$, so $z_2<y_2$. Along $s_2$ we have $[y_1,y_3]$ and $[z_1,z_3]$, so $z_3<y_3$. Then $[z_2,z_3]$ and $[y_2,y_3]$ along $s_1$ satisfy $z_2<y_2<x_3<z_3<y_3$ and cross. \emph{Both below $X$:} turn the stack upside down. \emph{$Y$ above and $Z$ below $X$.} Along $s_1$ we have $[y_2,y_3]$ and $[z_1,z_3]$, and $z_3<x_3<y_3$, so $z_3<y_2$. Along $s_2$ we have $[y_1,y_3]$ and $[z_1,z_2]$, and $z_1<y_1$, $z_2<y_3$, so $z_2<y_1$. Then $[y_1,y_2]$ and $[z_2,z_3]$ along $s_3$ satisfy $z_2<y_1<x_2<z_3<y_2$ and cross.

The second statement follows by induction on the number of bands. Choose $X$ with the smallest $x_3-x_1$. No other band has all its layers in $(x_1,x_3)$. By Lemma~\ref{l:alt} and the first statement at most one band $Y$ has layers in $(x_1,x_3)$, and it alternates with $X$. If there is none, $D(X)$ is disjoint from the other bands, and $X$ is a split unknot. Otherwise $D(X)$ meets the other bands in one point of $Y$, so $X$ is a meridian of $Y$. Without $X$ the link is a split union of Hopf links and unknots, and $Y$ is a split unknot in it, because $Y$ is linked with no other band. Together with its meridian it is a split Hopf link.
\end{proof}

\section{Computer searches}\label{s:search}

\subsection*{Stacks over one polygon} In a \emph{stack over a polygon} every layer covers the same polygon and joins two of its sides, the folds along one side are nested or disjoint, and every band is a folded strip of width $1$. We consider three cases: the equilateral triangle of height $1$, where each layer has length $1/\sqrt3$; the right isosceles triangle with legs $1$, with length $\half$ for each layer; and the unit square, with length $1$ for each layer, where a layer that joins adjacent sides is folded along a diagonal. Over the equilateral triangle a strip of width $1$ meets the sides in cyclic order, so these stacks are the rotated three-page presentations of \cite{Y3}, and the number of layers of a band is a multiple of $3$. Over the right triangle every layer joins the hypotenuse and a leg, and the leg changes at every fold along the hypotenuse, so the number of layers is a multiple of $4$. Stacks over the square are the same as the four-page presentations of \cite{Y4}.

\begin{proposition}[computer-assisted]\label{p:search}
The least total lengths of three bands that form the Borromean rings in one stack are $6\sqrt3\approx10.392$ over the equilateral triangle and $10$ over the right isosceles triangle and over the square. In particular the four-page index of the Borromean rings is $10$.
\end{proposition}

The program lists all smaller stacks of three bands up to rotation of the axis, and in integers it computes the linking numbers and, if they vanish, $\mu(123)$. For the smaller stacks there is none with linking numbers $0$ and $\mu(123)=\pm1$. This rests on the correctness of the program. All these smaller sizes, and $10$ layers over the square, were also run without the reduction by symmetry. Below, numbers of stacks are counted up to rotation and reflection of the axis and the symmetries of the polygon. For $10$ layers over the square the folding of Section~\ref{s:fold} is the only one. That the stacks of length $10$ over the right triangle ($29$ of them) and of length $6\sqrt3$ ($5$) form the Borromean rings was seen with SnapPy \cite{Sn}, except for one of length $10$, for which it was checked like Proposition~\ref{p:link}.

\subsection*{Numerical observations} Nothing in this paragraph is proved. We searched for shorter foldings with simulated annealing over the shapes of the three polygons and a common order of the layers ($3429$ runs with $10$ to $18$ creases), followed by jumps between local minima with up to $30$ creases. We found nothing shorter than $10$. Separated by the number of Moebius bands among the three, the shortest total lengths were $10.006$ (none), $10.576$ (one), $10.400$ (two) and $11.038$ (three). For one Moebius band the length still fell slowly when small pleats were added. Foldings without a common order of the layers were not searched.

\section{Questions}

Is $\mathcal B=10$? What is the infimum if one, two or three of the bands are Moebius bands? Our lower bound uses only that the Borromean rings are not split. A bound that uses that each ring must be passed twice, in opposite directions, should be much better. Already for the Hopf link of two untwisted rings the best constant seems to be open; it lies between $2$ and $4$, the length of a folding of Denne described in \cite[Section~2]{Y3}.

\section{How to check this paper, and how it was made}\label{s:check}

Programs, data and Lean files are in the folder \texttt{borromean} of
\begin{center}\url{https://github.com/makxs312/short-moebius-bands}.\end{center}
The programs \texttt{family.py}, \texttt{verify\_link.py}, \texttt{verify\_moves.py} and \texttt{controls.py} need only Python and its standard library, use exact fractions and run in a few seconds. The first one checks the inequalities of Lemma~\ref{l:family}. The second one checks the member $t=\frac1{1000}$ without Lemma~\ref{l:layers}: it finds a separating plane for every pair of parts and computes the linking numbers and $\mu(123)$. The third one checks the triangle moves and the final diagram. The last one makes sure that broken links are refused, among them a ring that surrounds one layer of $C$ instead of two, a strip that is too narrow, and three rings in a cyclic arrangement that looks Borromean and falls apart.

The finite part is also formalised in Lean~4, without \texttt{sorry} and with the standard axioms only: that the bands of the family are embedded and disjoint and have the stated lengths, for all rational $t>0$ and $0<r<t/2$; for $t=\frac1{1000}$ that they are closed strips of width $1$, that triangle moves lead to the standard diagram and to separated triangles for the pairs; and the first statement of Theorem~\ref{t:stack}, as a statement about heights. The smoothing lemma, the lower bound, the second statement of Theorem~\ref{t:stack} and the topological facts used in Section~\ref{s:link} are proved or quoted here, not in Lean.

\subsection*{Use of AI} The search programs, the exact checks, the Lean files, the proofs, the figures and the text were produced with Claude (Anthropic, Opus~5.6). The work started from a construction of length $2+2+8$ and a program to explore it, which the author had made before, also with the help of AI. The author posed the question, set the rules for the verification and takes responsibility for the paper. The author has checked and understood only the question and the conclusions, that is, what Theorems~\ref{t:upper} to~\ref{t:stack} say. No paper model of the folding has been made. A separate instance of the same model, which saw only the text, the data and the cited papers, acted as a referee and wrote its own programs. It found no fatal error, and most of its remarks have been taken into account. It was stopped before it had repeated the two largest enumerations of Section~\ref{s:search}. No human expert has checked the paper so far. A first version of the enumeration in Section~\ref{s:search} missed the stacks without diagonal folds. The numerical search found the folding of Section~\ref{s:fold} and so revealed the mistake.


\begin{thebibliography}{KNY}
\bibitem[D]{D} E.~Denne, \emph{Folded ribbon knots in the plane}, \href{https://arxiv.org/abs/1807.00691}{arXiv:1807.00691}.
\bibitem[KNY]{KNY} H.~Kim, S.~No and H.~Yoo, \emph{Linear upper bounds on the ribbonlength of knots and links}, \href{https://arxiv.org/abs/2409.13572}{arXiv:2409.13572}.
\bibitem[MS]{MS} N.~Montgomery and R.~E. Schwartz, \emph{The optimal twisted paper cylinder}, \href{https://arxiv.org/abs/2309.14033}{arXiv:2309.14033}.
\bibitem[S]{S} R.~E. Schwartz, \emph{The optimal paper Moebius band}, Ann. of Math. (2) \textbf{201} (2025), no.~1, 291--305, \href{https://arxiv.org/abs/2308.12641}{arXiv:2308.12641}.
\bibitem[Sn]{Sn} M.~Culler, N.~M. Dunfield, M.~Goerner and J.~R. Weeks, \emph{SnapPy, a computer program for studying the geometry and topology of $3$-manifolds}, \url{https://snappy.computop.org}.
\bibitem[Ya]{Yar} M.~Yaromych, \emph{Short paper bands with three to eleven half-twists}, 2026, \href{https://hexagonmath.org/2612.09149v1}{hexagon:2612.09149v1}.
\bibitem[Y1]{Y3} H.~Yoo, \emph{New upper bounds on the ribbonlength of alternating links with bipartite dual graphs}, \href{https://arxiv.org/abs/2601.10278}{arXiv:2601.10278}.
\bibitem[Y2]{Y4} H.~Yoo, \emph{Four-page index and linear upper bounds for ribbonlength}, \href{https://arxiv.org/abs/2602.13973}{arXiv:2602.13973}.
\end{thebibliography}
\end{document}